\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,textcomp}
\usepackage[letterpaper,margin=0.85in]{geometry}
\usepackage[unicode,hidelinks]{hyperref}
\DeclareUnicodeCharacter{00B7}{\ensuremath{\cdot}}
\DeclareUnicodeCharacter{2113}{\ensuremath{\ell}}
\DeclareUnicodeCharacter{2211}{\ensuremath{\sum}}
\DeclareUnicodeCharacter{03A3}{\ensuremath{\Sigma}}
\DeclareUnicodeCharacter{2212}{\ensuremath{-}}
\DeclareUnicodeCharacter{2264}{\ensuremath{\leq}}
\DeclareUnicodeCharacter{2265}{\ensuremath{\geq}}
\DeclareUnicodeCharacter{25A1}{\ensuremath{\square}}
\DeclareUnicodeCharacter{220E}{\ensuremath{\blacksquare}}
\begin{document}
\section{The Exact Pair Covering Number C(41,9,2) Is
27}\label{the-exact-pair-covering-number-c4192-is-27}

Tom Ball · Research initiator and depositor

\textbf{Abstract.} Every collection of nine-element blocks covering all
unordered pairs of a 41-element set has at least 27 blocks. The lower
bound follows from a counting argument using a point of replication five
and its induced partition. Together with Arhan Canli's known 27-block
construction, it gives C(41,9,2) = 27. The argument and witness have
been checked in Lean 4. This preprint has not been peer-reviewed.

\subsection{1. The lower bound}\label{the-lower-bound}

Suppose that at most 26 blocks of nine distinct points cover all pairs
of 41 points. Append arbitrary nine-element blocks to obtain exactly 26
indexed blocks if needed; repetitions cause no problem. Every point
appears at least five times, since four blocks give at most 32 of its 40
required neighbors. Call a point \emph{low} if it appears exactly five
times. Every pair containing a low point occurs exactly once: the five
blocks give exactly 40 places for its 40 neighbors. There are 26·9 = 234
incidences, only 29 above 41·5, so the number \emph{L} of low points is
at least 12.

Fix a low point \emph{x}. Its five blocks partition the other 40 points
into five classes of eight when \emph{x} is removed. Delete those five
blocks, leaving 21 residual blocks. Fix a class \emph{A}. Write
\emph{n}\textsubscript{j} for its intersection size with residual block
\emph{j}, \emph{R} = ∑\textsubscript{j} \emph{n}\textsubscript{j}, and
\emph{S} for the number of residual blocks with
\emph{n}\textsubscript{j} = 1. The 8·32 = 256 pairs between \emph{A} and
the other four classes must all occur in residual blocks, so
∑\textsubscript{j}
\emph{n}\textsubscript{j}(9−\emph{n}\textsubscript{j}) ≥ 256.

For each integer \emph{n} in 0,\ldots,8, the following inequality holds,
with 1{[}\emph{n} = 1{]} equal to one when \emph{n} = 1 and zero
otherwise:

\emph{n}(9−\emph{n}) + 2·1{[}\emph{n} = 1{]} ≤ 4\emph{n} + 6.

The slack is (\emph{n}−2)(\emph{n}−3) − 2·1{[}\emph{n} = 1{]}, which is
zero at 1, 2 and 3 and nonnegative at the other allowed integers.
Summing gives 256 + 2\emph{S} ≤ 4\emph{R} + 126, hence \emph{S} ≤
2\emph{R}−65.

Let ℓ be the number of low points in \emph{A}. Each occurs in four
residual blocks, and each of these blocks meets \emph{A} only at that
point: any other point of \emph{A} would repeat a pair already covered
in the removed block. These singleton blocks are distinct, so 4ℓ ≤
\emph{S} ≤ 2\emph{R}−65. By integrality, 2ℓ ≤ \emph{R}−33. Sum over the
five classes: the \emph{R} values total 21·9 = 189, and their low-point
counts sum to \emph{L}−1. Thus 2(\emph{L}−1) ≤ 189−165 = 24, so \emph{L}
≤ 13.

Let \emph{E} count incidences above six for the non-low points. Then 234
= 5\emph{L} + 6(41−\emph{L}) + \emph{E}, so \emph{E} = \emph{L}−12 ≤ 1.
Each point in \emph{A} lost exactly one incidence when we deleted the
five blocks through \emph{x}. Therefore \emph{R} = 4ℓ + 5(8−ℓ) +
\emph{E}\textsubscript{A} ≤ 41−ℓ, where \emph{E}\textsubscript{A} is the
share of \emph{E} in \emph{A}. If ℓ ≥ 3, then 2ℓ ≤ \emph{R}−33 forces
\emph{R} ≥ 39, but \emph{R} ≤ 38. Thus at most two low points lie in
each class. This gives \emph{L} ≤ 11, contrary to \emph{L} ≥ 12. Hence
C(41,9,2) ≥ 27. □

\subsection{2. The upper bound}\label{the-upper-bound}

Arhan Canli's construction below gives C(41,9,2) ≤ 27. Each row is one
block. The rows have nine distinct entries in \{1,\ldots,41\}; marking
the 36 unordered pairs within each row covers all 820 unordered pairs.
The lower bound in Section 1 does not use this construction. Together
the bounds give C(41,9,2) = 27.

\begin{verbatim}
 2  3  5 11 18 19 27 34 41
 1  7 11 28 30 32 33 34 35
 3  9 19 22 25 29 30 31 40
10 12 15 18 25 27 32 33 40
18 20 23 24 25 27 35 37 40
 4  9 26 29 32 33 38 39 41
 1  2  4  5 10 15 23 35 38
 1  3  6 13 14 19 24 32 33
 1 12 20 22 23 26 31 37 39
\end{verbatim}

\begin{verbatim}
 3  8 12 19 26 28 35 36 39
 6  9 11 12 16 17 29 34 35
 6  8 10 15 20 23 30 37 41
 3 10 15 16 17 19 21 23 28
 2  5  9 13 14 20 28 29 37
 7  9 10 13 14 15 23 29 36
 2  5  8 16 17 22 31 32 33
 4  8 11 13 14 25 34 38 40
13 14 16 17 18 26 27 30 39
\end{verbatim}

\begin{verbatim}
 1  7  8  9 18 21 24 27 29
10 11 15 22 24 26 31 34 39
 3  4  7 16 17 19 20 37 38
 2  5  6  7 21 25 26 39 40
 2  4  5 12 21 24 30 36 38
11 20 21 23 32 33 34 36 37
 1 16 17 24 25 28 36 40 41
 7 12 13 14 21 22 31 35 41
 4  6 18 22 27 28 31 36 38
\end{verbatim}

Construction © 2026 Arhan Canli (Quantavane),
\href{https://github.com/arhancanli/quantavane-covering-records/blob/main/coverings/C_41_9_2_27.txt}{source
data}, \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
Rows were displayed in three columns in the original PDF; point labels and block contents are
unchanged. The Lean check uses labels 0 through 40 by subtracting one.

\subsection{3. Verification and earlier
work}\label{verification-and-earlier-work}

Lean 4.33.1 checked both the lower bound for arbitrary collections and
the 27-block witness. The checked theorem,
\texttt{CoveringMatrix.exact\_covering\_41\_9\_2}, asserts a 27-block
cover exists and every cover has at least 27 blocks. An independent
local rebuild reproduced the check. Machine verification does not
establish publication priority.

Horsley's Theorem 14(a) gives the earlier lower bound of 26 here (r = 5,
d = 0; the ceiling of 533/21). Canli's public 27-block construction
yields the upper bound. A bounded literature search did not locate a
prior exact determination, but some relevant archival material was not
inspected in full. No claim of priority is made.

\subsection{Contributions and
disclosure}\label{contributions-and-disclosure}

Tom Ball proposed looking for a proof that 26 blocks are impossible
rather than trying to construct a 26-block cover, and proposed doing so
independently of the known construction. OpenAI models developed the
mathematics and Lean formalization and ran the local checks. Canli is
credited separately for the published witness. External review is
invited.

\subsection{References}\label{references}

1. D. Horsley. \emph{Generalising Fisher's inequality to coverings and
packings.} Combinatorica 37 (2017), 673--696.
\href{https://doi.org/10.1007/s00493-016-3326-9}{DOI:
10.1007/s00493-016-3326-9}. Theorem 14(a).

2. A. Canli (Quantavane).
\href{https://quantavane.com/results/coverings/c-41-9-2/}{C(41,9,2) ≤
27: covering design with 27 blocks.} 23 October 2026.
\end{document}